\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Symmetric linear ideal-proof-system refutations of Tseitin systems: an exact single-involution criterion},pdfauthor={Timothy Werby}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\F}{\mathbb{F}}
\newcommand{\kk}{\Bbbk}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Sys}{\mathrm{Sys}}
\newcommand{\Gh}{\widehat{G}}
\newcommand{\Kmax}{K_{\max}}

\title{Symmetric linear ideal-proof-system refutations of Tseitin systems: an exact single-involution criterion}
\author{Timothy Werby\\ {\small Independent Researcher, San Francisco}\\ {\small ORCID 0009-0007-6424-8303}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Dawar, Gr\"adel, Kullmann and Pago showed that symmetric linear refutations in the ideal proof system, those linear in the axioms' placeholder variables, need not exist. Take the Tseitin system of a connected simple graph $G$ with $n\ge2$ vertices and odd charge, with two variables per edge over a field of characteristic $2$ (for cubic $G$, their Cai--F\"urer--Immerman equations), and the group of automorphisms of $G$ combined with edge flips that preserve the system. A symmetric linear refutation exists if and only if no automorphism $t$ of order two obstructs: $t$ fixes a vertex on a cycle avoiding every edge fixed by $t$, or $t$ fixes no vertex and $G$ stays connected when the edges $\{x,t(x)\}$ are deleted. This is decidable in polynomial time from generators of $\mathrm{Aut}(G)$. For an odd prime $p$, an encoding modulo $p$ with $p$ variables per edge has the analogous criterion with automorphisms of order $p$.
\end{abstract}

\section{Introduction}

The ideal proof system (IPS) of Grochow and Pitassi \cite{GP18} refutes a system of polynomial equations by an algebraic circuit that computes a certificate of membership of $1$ in the ideal of the system. Dawar, Gr\"adel, Kullmann and Pago \cite{DGKP25} asked which systems that are invariant under a group of permutations of the variables have a refutation with the same symmetry. They proved that a symmetric refutation always exists \cite[Theorem~5]{DGKP25}, that a symmetric \emph{linear} refutation, one that is linear in the placeholder variables of the axioms, exists whenever the characteristic of the field is $0$ or prime to the order of the group \cite[Corollary~9]{DGKP25}, and that over $\F_2$ a symmetric linear refutation may fail to exist \cite[Example~6]{DGKP25}. For the Cai--F\"urer--Immerman (CFI) equations of a cubic graph over $\F_2$, with the group of edge flips, they constructed a symmetric linear refutation of size $O(2^{|E|})$ and asked whether this size can be improved \cite[Theorem~16 and the paragraph after it]{DGKP25}.

This note enlarges the group of edge flips by the automorphisms of the base graph, and replaces cubic graphs by arbitrary connected simple graphs with at least two vertices. Over a field of characteristic $2$ the existence of a symmetric linear refutation is then no longer automatic (for the edge flips alone it is, see the Scope paragraph), and Theorem~\ref{thm:main} answers it exactly by a condition on single automorphisms of order two. Linear refutations are a basic restricted form of refutation in the ideal proof system, and Tseitin systems are the standard hard examples of proof complexity; the criterion says for which graphs symmetry under the base automorphisms rules out every linear refutation, whatever its size, and which automorphism is to blame.

\paragraph{Symmetric linear refutations.} Let $\kk$ be a field, $X$ a finite set of variables, and $\mathcal F_0\subseteq\kk[X]$ a finite set of polynomials. The \emph{axioms} are $\mathcal F=\mathcal F_0\cup\{x^2-x: x\in X\}$; the polynomials $x^2-x$ are the Boolean axioms. Let $\Gamma$ be a finite group acting on $X$. For $\gamma\in\Gamma$ and $q\in\kk[X]$ let $\gamma\cdot q$ be $q$ with every variable $x$ replaced by $\gamma(x)$, and assume $\gamma\cdot f\in\mathcal F_0$ for all $f\in\mathcal F_0$ and $\gamma\in\Gamma$. Take a new variable $y_f$ for every axiom $f$, with $\gamma(y_f)=y_{\gamma\cdot f}$. A \emph{$\Gamma$-symmetric linear refutation} of $\mathcal F$ over $\kk$ is a polynomial
\[
C=\sum_{f\in\mathcal F}y_f\,g_f,\qquad g_f\in\kk[X],\qquad\text{with}\quad \sum_{f\in\mathcal F}g_f\,f=1\quad\text{and}\quad\gamma\cdot C=C\ \text{ for every }\gamma\in\Gamma .
\]
Invariance of $C$ says $g_{\gamma\cdot f}=\gamma\cdot g_f$ for all $f$ and $\gamma$. In \cite[Definitions~3 and~4]{DGKP25} a symmetric linear refutation is a $\Gamma$-symmetric circuit computing such a $C$. A $\Gamma$-symmetric circuit computes a $\Gamma$-invariant polynomial \cite[Section~2]{DGKP25}, and the circuit that writes a $\Gamma$-invariant polynomial as the sum of its monomials is $\Gamma$-symmetric \cite[proof of Theorem~7]{DGKP25}. So a refutation in their sense exists if and only if one exists in ours; sizes of circuits play no role in this note.

\paragraph{The Tseitin system.} Throughout, $G=(V,E)$ is a connected simple graph with $n\ge2$ vertices, $E(v)$ is the set of edges at a vertex $v$, and $c\in\F_2^V$ is an \emph{odd charge}: $\sum_{v}c_v=1$ (here $\F_2^V$ and $\F_2^E$ are the vectors over $\F_2$ indexed by $V$ and by $E$). The variable $x_{e,i}$ is meant to say that the edge $e$ carries the value $i\in\F_2$; the axiom $O_e$ says that exactly one of $x_{e,0},x_{e,1}$ is $1$, and each axiom $V_{v,s}$ says, by a polynomial of degree $1$ in the variables $x_{e,s_e}$, that the values at $v$ sum to $c_v$; all patterns $s\in\F_2^{E(v)}$ are taken so that the system is closed under the flips of values defined below. The system $\mathcal F(G,c)$ has the variables $x_{e,i}$ ($e\in E$, $i\in\F_2$) and the axioms
\[
O_e=x_{e,0}+x_{e,1}+1\quad(e\in E),\qquad
V_{v,s}=\sum_{e\in E(v)}x_{e,s_e}+\sum_{e\in E(v)}s_e+\deg(v)+c_v\quad(v\in V,\ s\in\F_2^{E(v)}),
\]
together with the Boolean axioms. At a $0/1$ point with $x_{e,i}=1$ exactly when $i=a_e$, every $O_e$ vanishes and $V_{v,s}$ takes the value $\sum_{e\in E(v)}a_e+c_v$. So $\mathcal F(G,c)$ expresses the Tseitin equations $\sum_{e\in E(v)}a_e=c_v$ ($v\in V$), which have no solution because their left sides sum to $0$ and $c$ is odd. For cubic $G$ and $c_v=1+[v=u]$ this is the system $F_{\mathrm{CFI}}(G,u,1)$ of \cite[Definition~14]{DGKP25}.

For $d\in\F_2^E$ put $\partial d(v)=\sum_{e\in E(v)}d_e$. Let
\[
\Gh=\Gh(G,c)=\{(\pi,d):\ \pi\in\Aut(G),\ d\in\F_2^E,\ \partial d=c+c\circ\pi\},
\]
acting on the variables by
\[
(\pi,d):\ x_{e,i}\mapsto x_{\pi(e),\,i+d_e}.
\]
In words, $(\pi,d)$ moves the edges by the automorphism $\pi$ and flips the values on the edges where $d_e=1$; the condition on $d$ makes the constant terms of the axioms match.
The element $(\pi,d)$ maps $O_e$ to $O_{\pi(e)}$ and $V_{v,s}$ to $V_{\pi(v),s'}$ with $s'_{\pi(e)}=s_e+d_e$; the constant terms agree exactly because $\partial d(v)=c_v+c_{\pi(v)}$. The product is $(\pi',d')(\pi,d)=(\pi'\pi,\ d+d'\circ\pi)$, so $\Gh$ is a group and $\mathcal F(G,c)$ is $\Gh$-invariant. The projection $\rho:\Gh\to\Aut(G)$ is onto, because $c+c\circ\pi$ has even weight and $G$ is connected. Its kernel is the cycle space $\{d:\partial d=0\}$, the group of edge flips of \cite{DGKP25}.

\paragraph{Obstructing automorphisms.} For a subgroup $H\le\Aut(G)$ let $V^H$ be the set of vertices fixed by every element of $H$ and $F_H$ the set of edges $e$ with $h(e)=e$ (as a set) for every $h\in H$. For a set $F$ of edges, $G-F$ is the graph $(V,E\setminus F)$.

\begin{definition}\label{def:obstruct}
A subgroup $H\le\Aut(G)$ \emph{obstructs} (in $G$) if either $V^H\neq\emptyset$ and some vertex of $V^H$ lies on a cycle of $G-F_H$, or $V^H=\emptyset$ and $G-F_H$ is connected. An automorphism $t$ obstructs if the group $\langle t\rangle$ does.
\end{definition}

A \emph{$2$-group} is a finite group whose order is a power of $2$, and a $2$-subgroup is a subgroup that is a $2$-group. For an involution $t$ (an automorphism of order two) of $G$, or of any graph, write $V^t=V^{\langle t\rangle}$, $F_t=F_{\langle t\rangle}$ and $R_t=\{\{x,t(x)\}\in E\}$, the set of edges whose ends are exchanged by $t$. Then $F_t$ consists of $R_t$ and the edges with both ends fixed. So $t$ obstructs if and only if $t$ fixes a vertex and some $t$-fixed vertex lies on a cycle of $G-F_t$, or $t$ fixes no vertex and $G-R_t$ is connected. For a subgroup $H$, call a vertex of $V^H$ \emph{free} if it lies on a cycle of $G-F_H$; when $V^H\neq\emptyset$, $H$ obstructs if and only if some vertex of $V^H$ is free.

\paragraph{Examples.} Number the vertices of a cycle $0,1,\dots$ in cyclic order. (a) In $C_4$ the reflection $t$ fixing $0$ and $2$ exchanges $1$ and $3$, which are not adjacent; so $F_t=\emptyset$, the fixed vertex $0$ lies on the cycle $C_4$ itself, and $t$ obstructs. (b) In $C_5$ the reflection $t$ fixing $0$ exchanges $1,4$ and $2,3$; $F_t=R_t=\{\{2,3\}\}$, and $C_5-F_t$ is a path, so $t$ does not obstruct. (c) In $C_4$ the rotation by two steps fixes no vertex and $R_t=\emptyset$, so it obstructs. (d) In $K_2$ the exchange of the two ends fixes no vertex, $R_t$ is the one edge, and $K_2-R_t$ is disconnected: it does not obstruct.

A \emph{block} of $G$ is a maximal connected subgraph without a cut vertex; it is a single edge with its two ends or a $2$-connected graph (at least three vertices). For a block $B$ let $A_B\le\Aut(B)$ be the group of restrictions to $B$ of the automorphisms $g$ of $G$ with $g(B)=B$.

\begin{theorem}\label{thm:main}
Let $G$ be a connected simple graph with $n\ge2$ vertices, $c$ an odd charge, and $\kk$ a field of characteristic $2$. The following are equivalent.
\begin{enumerate}[(1)]
\item $\mathcal F(G,c)$ has no $\Gh(G,c)$-symmetric linear refutation over $\kk$.
\item Some $2$-subgroup of $\Aut(G)$ obstructs.
\item Some involution of $\Aut(G)$ obstructs.
\item \textup{($\alpha$)} There are a cut vertex $v$ of $G$, a component $M$ of $G-v$ containing at least two neighbors of $v$, and $g\in\Aut(G)$ with $g(v)=v$ and $g(M)\neq M$; or \textup{($\beta$)} there are a $2$-connected block $B$ of $G$ and an involution $y\in A_B$ that obstructs in the graph $B$.
\end{enumerate}
\end{theorem}

In (4), ($\alpha$) is an obstruction made by permuting the branches at a cut vertex, and ($\beta$) one that lives inside a single $2$-connected block.

\paragraph{Scope.} The theorem holds for every connected simple graph with at least two vertices, of whatever degrees, every odd charge and every field of characteristic $2$; conditions (2)--(4) involve neither the charge nor the field. It concerns the group $\Gh(G,c)$ and the existence of invariant certificates that are linear in the variables $y_f$. It gives no bound on the size or degree of a refutation when one exists, says nothing about symmetric refutations that are not linear (these always exist \cite[Theorem~5]{DGKP25}), and of the subgroups of $\Gh$ it treats only the group of edge flips: for that group a symmetric linear refutation exists for every connected $G$ and odd charge, by Lemma~\ref{lem:fix} and Proposition~\ref{prop:smith} with $Q=1$ (as $F_1=E$, the trivial group never obstructs); for cubic $G$ this is the existence part of \cite[Theorem~16]{DGKP25}. In particular, this does not give a size lower bound for the question asked after \cite[Theorem~16]{DGKP25}.

\paragraph{Idea of the proof.} A symmetric certificate, evaluated at a $0/1$ point fixed by a $2$-subgroup $K$ of the symmetry group, sees each $K$-orbit of axioms an even number of times unless the axiom is $K$-invariant. For axioms of degree at most one this is the only obstruction (Lemma~\ref{lem:fix}; part (b), the converse, is proved in Appendix~\ref{app:fixb}). For the Tseitin system, a $2$-subgroup of $\Gh$ lying over $Q\le\Aut(G)$ with a fixed $0/1$ point at which its invariant axioms vanish exists if and only if $Q$ obstructs (Proposition~\ref{prop:smith}); when $Q$ fixes a vertex, the proof reduces this to the solvability of a Tseitin system on the $Q$-fixed vertices, in which a fixed vertex on a cycle of $G-F_Q$ imposes no equation. To replace $Q$ by one involution we work inside one block of $G$: an involution of a block extends to $G$ by reordering the action on the parts of $G$ hanging off the block, and a $2$-group in which no element other than the identity fixes a vertex of the block is handled by a parity argument on the two sides of a deleted set of edges.

\paragraph{Further results.} For $2$-connected graphs of minimum degree at least $3$ the criterion becomes a condition on $|\Aut(G)|$ and on its involutions without fixed vertex.

\begin{corollary}\label{cor:2conn}
Let $G$ be $2$-connected with minimum degree at least $3$, $c$ an odd charge and $\kk$ a field of characteristic $2$. Then $\mathcal F(G,c)$ has a $\Gh$-symmetric linear refutation over $\kk$ if and only if $|\Aut(G)|$ is odd, or $|\Aut(G)|\equiv2\pmod 4$ and every involution $t$ of $\Aut(G)$ fixes no vertex and has $G-R_t$ disconnected. If moreover $n$ is odd, a refutation exists if and only if $|\Aut(G)|$ is odd.
\end{corollary}

\begin{example}\label{ex:small}
(a) If $G$ is a tree, a $\Gh$-symmetric linear refutation exists: a tree has no $2$-connected block, and a component of $G-v$ contains one neighbor of $v$. (b) For the cycle $C_n$ ($n\ge3$) a $\Gh$-symmetric linear refutation exists if and only if $n$ is odd (proved at the end of Section~\ref{sec:proofmain}). (c) For the complete graph $K_n$ with $n\ge4$ none exists, by Corollary~\ref{cor:2conn}, since $4$ divides $n!$.
\end{example}

\begin{theorem}\label{thm:decide}
There is an algorithm that, given a connected simple graph $G$ with $n\ge2$ vertices and a list of $\ell$ permutations of $V$ generating $\Aut(G)$, decides whether some involution of $\Aut(G)$ obstructs, in time polynomial in $n$ and $\ell$. It makes at most $3n$ computations of a point stabilizer in a permutation group on at most $2n-1$ points, and tests at most $|V(B)|+1$ involutions on each $2$-connected block $B$.
\end{theorem}

The procedure lists neither $\Aut(G)$ nor its involutions; a star with $n-1$ leaves already has at least $2^{\lfloor(n-1)/2\rfloor}-1$ automorphisms of order two (fix $\lfloor(n-1)/2\rfloor$ disjoint pairs of leaves and exchange the leaves in any nonempty set of these pairs).

For an odd prime $p$, Appendix~\ref{app:oddp} treats the Tseitin system modulo $p$ in a one-hot encoding with $p$ variables per edge, over a field of characteristic $p$. Theorem~\ref{thm:oddp} there states: a symmetric linear refutation exists if and only if no automorphism of order $p$ either fixes no vertex or fixes a vertex lying on a cycle that avoids every edge with two fixed ends; equivalently, $p$ divides no $|A_B|$ for a $2$-connected block $B$, and no cut vertex $v$ has a component $M$ of $G-v$ that contains two neighbors of $v$ and whose orbit, under the action of the stabilizer of $v$ on the components of $G-v$, has at least $p$ members.

\paragraph{Proof map.} Section~\ref{sec:fix} turns the existence of a symmetric linear refutation into a question about $0/1$ points fixed by $2$-subgroups of the symmetry group (Lemma~\ref{lem:fix}), and Section~\ref{sec:smith} computes these fixed points for the Tseitin system (Proposition~\ref{prop:smith}); together they give (1)$\Leftrightarrow$(2). Section~\ref{sec:proofmain} then works in one block of $G$: a case analysis of an obstructing $2$-group gives (4), and an involution of a block, extended to $G$ by Lemma~\ref{lem:straight}, gives (3). Section~\ref{sec:decide} shows that few involutions per block need to be tested.

\paragraph{Credit and priority.} The ideal proof system is due to Grochow and Pitassi \cite{GP18}. Symmetric refutations, the system $\mathcal F(G,c)$ for cubic graphs and the group of edge flips are from Dawar, Gr\"adel, Kullmann and Pago \cite[Definitions~4 and~14 and the paragraph after Definition~14]{DGKP25}; the evaluation in part~(a) of Lemma~\ref{lem:fix} is that of \cite[Example~6]{DGKP25}, which is the case of the whole group and the all-zero point. The algorithm uses the polynomial-time permutation group algorithms of Furst, Hopcroft and Luks in the form of \cite[Lemma~1.2]{Luk82}. The facts on blocks are standard \cite[Section~3.1]{Die25}. To our knowledge, Theorems~\ref{thm:main}, \ref{thm:decide} and~\ref{thm:oddp} have not been stated before.

\section{A fixed-point criterion}\label{sec:fix}

Let $\kk$, $X$, $\mathcal F_0$, $\mathcal F$ and $\Gamma$ be as in the introduction, with $\kk$ of characteristic $p>0$. For $\gamma\in\Gamma$ and a point $b\in\kk^X$ put $\gamma b=b\circ\gamma^{-1}$, so that $(\gamma\cdot q)(\gamma b)=q(b)$ for every polynomial $q$. Let $K\le\Gamma$ be a subgroup. A point $b$ is \emph{$K$-fixed} if $\kappa b=b$ for all $\kappa\in K$, and a polynomial $f$ is \emph{$K$-invariant} if $\kappa\cdot f=f$ for all $\kappa\in K$. Let
\[
\Sys(K)=\{\,b\in\{0,1\}^X:\ b\text{ is $K$-fixed and } f(b)=0\text{ for every $K$-invariant }f\in\mathcal F_0\,\}.
\]
In words, $\Sys(K)$ is the set of $0/1$ points that are fixed by $K$ and satisfy every axiom of $\mathcal F_0$ that $K$ fixes. Thus $\Gamma$ acts in four compatible ways: on the variables, on polynomials by substitution, on points by $\gamma b=b\circ\gamma^{-1}$, and on the placeholders by $\gamma(y_f)=y_{\gamma\cdot f}$.

\begin{lemma}\label{lem:fix}
\textup{(a)} If $\Sys(K)\neq\emptyset$ for some $p$-subgroup $K\le\Gamma$, then $\mathcal F$ has no $\Gamma$-symmetric linear refutation over $\kk$.

\textup{(b)} If every polynomial of $\mathcal F_0$ has degree at most $1$ and $\Sys(K)=\emptyset$ for every $p$-subgroup $K\le\Gamma$, then $\mathcal F$ has a $\Gamma$-symmetric linear refutation over $\kk$.
\end{lemma}

\begin{proof}
(a) Let $C=\sum_f y_fg_f$ be a $\Gamma$-symmetric linear refutation and $b\in\Sys(K)$. The Boolean axioms vanish at $b$, so $\sum_{f\in\mathcal F_0}g_f(b)f(b)=1$. For $\kappa\in K$ and $f\in\mathcal F_0$ we have $g_{\kappa\cdot f}(b)\,(\kappa\cdot f)(b)=(\kappa\cdot(g_ff))(b)=(g_ff)(\kappa^{-1}b)=(g_ff)(b)$. So a $K$-orbit $\mathcal O$ of $\mathcal F_0$ containing $f$ contributes $|\mathcal O|\,g_f(b)f(b)$ to the sum. If $|\mathcal O|>1$ this is $0$ in $\kk$, as $|\mathcal O|$ is a power of $p$. If $|\mathcal O|=1$, then $f$ is $K$-invariant and $f(b)=0$. The sum is $0$, a contradiction.

(b) is proved in Appendix~\ref{app:fixb}: on a Sylow $p$-subgroup $P$ of $\Gamma$ one defines multipliers orbit by orbit as functions on $\{0,1\}^X$, lifts them to polynomials, which is where the degree bound is used, and averages over the cosets of $P$.
\end{proof}

\section{Fixed points of the Tseitin system}\label{sec:smith}

In this section $\kk$ has characteristic $2$ and $\Sys(K)$ refers to $\mathcal F(G,c)$ with the group $\Gh(G,c)$.

\begin{proposition}\label{prop:smith}
Let $c$ be an odd charge and $Q\le\Aut(G)$ a $2$-group. There is a $2$-subgroup $K\le\Gh(G,c)$ with $\rho(K)=Q$ and $\Sys(K)\neq\emptyset$ if and only if $Q$ obstructs.
\end{proposition}

\begin{proof}
\emph{Overview.} (i) The left side does not depend on the odd charge, so we may take $c=1_u$. (ii) Every $2$-subgroup $K$ with $\rho(K)=Q$ and $\Sys(K)\neq\emptyset$ lies in one largest candidate $\Kmax(Q)$, and it suffices to look at $\Kmax(Q)$. (iii) If $V^Q\neq\emptyset$, $\Sys(\Kmax(Q))$ is nonempty if and only if a Tseitin system on the $Q$-fixed vertices, in which free vertices impose no equation, is solvable. (iv) If $V^Q=\emptyset$, the condition becomes: $G-F_Q$ is connected.

\emph{Change of charge.} Let $c'$ be another odd charge. As $G$ is connected and $c+c'$ has even weight, there is $d_0\in\F_2^E$ with $\partial d_0=c+c'$. The permutation $\varsigma: x_{e,i}\mapsto x_{e,i+d_{0,e}}$ of the variables maps the axiom $V_{v,s}$ of $\mathcal F(G,c)$ to the axiom $V_{v,s+d_0}$ of $\mathcal F(G,c')$ (the constant terms agree because $\partial d_0(v)=c_v+c'_v$), and $\varsigma\,(\pi,d)\,\varsigma^{-1}=(\pi,\ d+d_0+d_0\circ\pi)$, an element of $\Gh(G,c')$. So conjugation by $\varsigma$ maps the $2$-subgroups $K$ of $\Gh(G,c)$ with $\rho(K)=Q$ onto those of $\Gh(G,c')$, and $b\mapsto\varsigma b$ maps $\Sys(K)$ onto $\Sys(\varsigma K\varsigma^{-1})$. Hence the left side of the proposition does not depend on the odd charge, and we may take $c=1_u$, the indicator of one vertex $u$, with $u\in V^Q$ if $V^Q\neq\emptyset$.

\emph{Invariant axioms.} Let $(\sigma,d)\in\Gh$. If $(\sigma,d)$ fixes $O_e$, then $\sigma(e)=e$. If it fixes $V_{v,s}$, then $\sigma(v)=v$: the variables of $V_{v,s}$ lie on $E(v)$ and those of its image on $E(\sigma(v))$, so $E(\sigma(v))=E(v)$, which gives $\sigma(v)=v$ unless $G$ is a single edge $e$ whose ends $\sigma$ exchanges; in that case $d_e=\partial d(v)=1$ and the variable $x_{e,s_e}$ is moved. For $\sigma(v)=v$, the element $(\sigma,d)$ fixes $V_{v,s}$ if and only if $s_{\sigma(e)}=s_e+d_e$ for all $e\in E(v)$.

\emph{Reduction to one group.} Put
\[
\Kmax=\Kmax(Q)=\{(\sigma,d)\in\Gh:\ \sigma\in Q,\ d_e=0\text{ for all }e\in F_Q\}.
\]
This is a subgroup (for $e\in F_Q$ the product of two elements has offset $d_e+d'_{\sigma(e)}=0$), and a $2$-group, since its elements with $\sigma=1$ form an elementary abelian $2$-group and its image under $\rho$ lies in $Q$. We claim: \emph{if $K\le\Gh$ is a $2$-group with $\rho(K)=Q$ and $b\in\Sys(K)$, then $K\le\Kmax$, and the point $b'$ that agrees with $b$ on the variables $x_{e,i}$ with $e\in F_Q$ and is $0$ on all other variables lies in $\Sys(\Kmax)$.} Let $e\in F_Q$. Then $O_e$ is $K$-invariant, so $b_{e,0}\neq b_{e,1}$. An element $(\sigma,d)\in K$ with $d_e=1$ would exchange $x_{e,0}$ and $x_{e,1}$, and $b$ is $K$-fixed; so $d_e=0$. Hence $K\le\Kmax$ and $\rho(\Kmax)=Q$. Every element of $\Kmax$ fixes each variable on the edges of $F_Q$ and permutes the other variables, so $b'$ is $\Kmax$-fixed. A $\Kmax$-invariant axiom is $K$-invariant, so it vanishes at $b$. If it is $O_e$, then $e\in F_Q$ and $b'$ agrees with $b$ on its variables. If it is $V_{v,s}$, then $v\in V^Q$. Let $\mathcal O\subseteq E(v)\setminus F_Q$ be a $Q$-orbit. Each element of $K$ permutes the variables $x_{f,s_f}$, $f\in E(v)$, of $V_{v,s}$, and $K$ acts transitively on $\{x_{f,s_f}:f\in\mathcal O\}$ because $\rho(K)=Q$. As $b$ is $K$-fixed it is constant on this set, whose size $|\mathcal O|$ is a power of $2$ greater than $1$. So $\sum_{f\in\mathcal O}b_{f,s_f}=0$ in $\kk$, and $V_{v,s}(b)=V_{v,s}(b')$, as $b'$ vanishes on these variables and agrees with $b$ on the variables of $E(v)\cap F_Q$. This proves the claim. Consequently the left side of the proposition holds if and only if
\[
\rho(\Kmax(Q))=Q\quad\text{and}\quad\Sys(\Kmax(Q))\neq\emptyset. \tag{$*$}
\]

\emph{Case $V^Q\neq\emptyset$, $c=1_u$ with $u\in V^Q$.} Now $c+c\circ\sigma=0$ for $\sigma\in Q$, so $\Kmax=\{(\sigma,d):\sigma\in Q,\ d\in Z_Q\}$, where $Z_Q$ is the set of $d$ with $\partial d=0$ and $d=0$ on $F_Q$, the cycle space of $G-F_Q$; in particular $\rho(\Kmax)=Q$. An edge lies in some element of $Z_Q$ if and only if it lies on a cycle of $G-F_Q$. Recall that $v\in V^Q$ is free if $v$ lies on a cycle of $G-F_Q$. For $v\in V^Q$ let $\Phi_v=E(v)\cap F_Q$; as $G$ is simple, $\Phi_v$ is the set of edges from $v$ to other vertices of $V^Q$, and every $Q$-orbit on $E(v)\setminus\Phi_v$ has even size. If $v$ is free, some $(1,d)\in\Kmax$ has $d_f=1$ for an edge $f\in E(v)$, and it fixes no $V_{v,s}$. If $v$ is not free, every $d\in Z_Q$ vanishes on $E(v)$, and $V_{v,s}$ is $\Kmax$-invariant if and only if $s$ is constant on the $Q$-orbits of $E(v)$.

Let $b$ be a $\Kmax$-fixed $0/1$ point with $O_e(b)=0$ for all $e\in F_Q$, and define $a_e$ for $e\in F_Q$ by $b_{e,a_e}=1$. Let $v\in V^Q$ be not free and $V_{v,s}$ invariant. Since $(\sigma,0)\in\Kmax$ for $\sigma\in Q$, the values $b_{f,s_f}$ and $s_f$ are constant on each $Q$-orbit of $E(v)\setminus\Phi_v$, so their sums over $E(v)\setminus\Phi_v$ are $0$. For $e\in\Phi_v$, $b_{e,s_e}=1+a_e+s_e$. Hence
\[
V_{v,s}(b)=\sum_{e\in\Phi_v}(1+a_e+s_e)+\sum_{e\in\Phi_v}s_e+\deg(v)+c_v=\sum_{e\in\Phi_v}a_e+c_v ,
\]
because $\deg(v)-|\Phi_v|$ is even. Conversely, given values $a_e\in\F_2$ on the edges with both ends in $V^Q$, the point with $b_{e,i}=[i=a_e]$ on these edges, $b_{e,i}=[i=0]$ on the other edges of $F_Q$, and $0$ elsewhere is $\Kmax$-fixed. So $\Sys(\Kmax)\neq\emptyset$ if and only if the system
\[
\sum_{e\in\Phi_v}a_e=[v=u]\qquad\text{for every }v\in V^Q\text{ that is not free}
\]
is solvable. This is a Tseitin system on the graph $T_Q$ with vertex set $V^Q$ and the edges of $G$ inside $V^Q$, with free vertices unconstrained. On a component of $T_Q$ that contains a free vertex it is solvable; on a component without free vertex it is solvable if and only if the charges sum to $0$, that is, if and only if the component does not contain $u$. So, for $c=1_u$, $(*)$ holds if and only if the component of $u$ in $T_Q$ contains a free vertex. If $Q$ obstructs, take for $u$ a free vertex: $(*)$ holds, and with it the left side of the proposition, for $c=1_u$ and hence for every odd charge. If the left side holds, then $(*)$ holds for $c=1_u$ with any $u\in V^Q$, a free vertex exists, and $Q$ obstructs.

\emph{Case $V^Q=\emptyset$, $c=1_u$.} We show that $(*)$ holds if and only if $G-F_Q$ is connected. ($\Rightarrow$) Assume $(*)$, so $\rho(\Kmax)=Q$, and let $D$ be the component of $u$ in $G-F_Q$. For $\sigma\in Q$ there is $d$ vanishing on $F_Q$ with $\partial d=1_u+1_{\sigma^{-1}(u)}$, so $\sigma^{-1}(u)\in D$. The group $Q$ preserves $F_Q$ and permutes the components of $G-F_Q$; as $\sigma(u)\in D$, we get $\sigma(D)=D$ for all $\sigma\in Q$. Let $\{x,x'\}\in F_Q$ with $x\in D$. Some $\sigma\in Q$ moves $x$, and it preserves $\{x,x'\}$, so $x'=\sigma(x)\in D$. Thus $D$ is closed under all edges of $G$, and $D=V$. ($\Leftarrow$) Let $G-F_Q$ be connected. For $\sigma\in Q$ a path in $G-F_Q$ from $u$ to $\sigma^{-1}(u)$ gives $d$ with $(\sigma,d)\in\Kmax$, so $\rho(\Kmax)=Q$. The $\Kmax$-invariant axioms are the $O_e$ with $e\in F_Q$, since $V^Q=\emptyset$. The point with $b_{e,i}=[i=0]$ for $e\in F_Q$ and $0$ elsewhere is $\Kmax$-fixed and satisfies them.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, (1)$\Leftrightarrow$(2)]
The axioms $O_e$ and $V_{v,s}$ have degree $1$. By Lemma~\ref{lem:fix}, (1) holds if and only if $\Sys(K)\neq\emptyset$ for some $2$-subgroup $K\le\Gh$. The image $\rho(K)$ is a $2$-subgroup of $\Aut(G)$. By Proposition~\ref{prop:smith} such a $K$ exists if and only if some $2$-subgroup of $\Aut(G)$ obstructs.
\end{proof}

\section{From a 2-group to one involution}\label{sec:proofmain}

\subsection{Blocks}

Two different blocks of $G$ share at most one vertex, and such a vertex is a cut vertex of $G$; every edge lies in exactly one block; and the bipartite graph on the blocks and the cut vertices, in which a cut vertex is joined to the blocks containing it, is a tree \cite[Section~3.1 and Lemma~3.1.4]{Die25}. A cycle is a connected subgraph without a cut vertex, so it lies in one block. For a $2$-connected block $B$ and $b\in V(B)$, the \emph{lobe} $L_b$ is the subgraph induced on $b$ and all components of $G-b$ that contain no vertex of $B$. For example, if $G$ is a triangle with a path attached at one vertex $b$, then for the block $B$ formed by the triangle, $L_b$ is $b$ with the attached path, and the other two lobes are single vertices.

\begin{lemma}\label{lem:blocks}
\textup{(a)} If $B\neq B'$ are blocks containing the vertex $v$, then $B-v$ and $B'-v$ lie in different components of $G-v$.

\textup{(b)} Let $B$ be a $2$-connected block. The vertex sets of the lobes $L_b$ ($b\in V(B)$) partition $V$; each $L_b$ is connected and meets $B$ only in $b$; every edge of $G$ lies in $B$ or in exactly one lobe; and a path of $G$ between two vertices of $B$ lies in $B$.

\textup{(c)} Every subgroup $H\le\Aut(G)$ fixes a cut vertex of $G$ or maps some block onto itself.
\end{lemma}

Parts (a) and (b) follow from the maximality of blocks and part (c) from the tree of blocks and cut vertices; the proof is in Appendix~\ref{app:blocks}.

\subsection{Four lemmas}

\begin{lemma}\label{lem:path}
Let $H\le\Aut(G)$ and let $x_0,x_1,\dots,x_m$ be a path in $G$ with $x_0\neq x_m$ both in $V^H$ and $x_1\notin V^H$. Then $x_0$ lies on a cycle of $G-F_H$.
\end{lemma}

\begin{proof}
Let $W\in\F_2^E$ be the edge set of the path and let $a\in H$ with $a(x_1)\neq x_1$; one exists because $x_1\notin V^H$. Put $d=W+a(W)$. Both $W$ and $a(W)$ have boundary $1_{x_0}+1_{x_m}$, so $\partial d=0$. An edge $e\in F_H$ lies in $a(W)$ if and only if $e=a^{-1}(e)$ lies in $W$, so $d$ contains no edge of $F_H$. The edge $\{x_0,x_1\}$ lies in $W$; it lies in $a(W)$ only if $\{x_0,a^{-1}(x_1)\}$ lies in $W$, which is false because $W$ has one edge at its end $x_0$ and $a^{-1}(x_1)\neq x_1$. So $d$ is an even subgraph of $G-F_H$ containing an edge at $x_0$, and an even subgraph is an edge-disjoint union of cycles.
\end{proof}

\begin{lemma}\label{lem:free}
Let $Y$ be a connected graph.

\textup{(a)} If $t\in\Aut(Y)$ is an involution, then $Y-R_t$ is connected or has exactly two components $D$ and $t(D)$.

\textup{(b)} If $L\le\Aut(Y)$ is a $2$-group of order at least $4$ in which only the identity fixes a vertex, then some involution $t\in L$ has $Y-R_t$ connected.
\end{lemma}

\begin{proof}
(a) $t$ permutes the components of $Y-R_t$. If $t(D)=D$ for a component $D$, then $D$ is closed under the edges of $R_t$, hence under all edges of $Y$, and $D=V(Y)$. Otherwise each component $D$ is joined by the edges of $R_t$ only to $t(D)$, so $D\cup t(D)$ is closed under all edges and equals $V(Y)$.

(b) A $2$-group of order at least $4$ has a subgroup of order $4$, so $L$ contains a cyclic group of order $4$ or a group $\{1,a,b,ab\}$ with $a^2=b^2=1$ and $ab=ba$. For an involution $t\in L$ with $Y-R_t$ disconnected, and $s\in L$ commuting with $t$, we have $s(R_t)=R_t$, so $s$ permutes the two components of $Y-R_t$; let $\chi_t(s)\in\F_2$ be $1$ if it exchanges them. Then $\chi_t$ is a homomorphism on the centralizer of $t$ (a product of two such elements exchanges the two components if and only if exactly one factor does), and $\chi_t(t)=1$ by (a). If $g\in L$ has order $4$ and $t=g^2$ had $Y-R_t$ disconnected, then $\chi_t(t)=2\chi_t(g)=0$, a contradiction. In the second case put $a_1=a$, $a_2=b$, $a_3=ab$ and suppose $Y-R_{a_i}$ is disconnected for $i=1,2,3$; then each $R_{a_i}$ is nonempty. For $i\neq j$ an edge $\{x,a_i(x)\}$ of $R_{a_i}$ is not in $R_{a_j}$ (otherwise $a_i(x)=a_j(x)$ and $a_i^{-1}a_j$ fixes $x$), so $x$ and $a_i(x)$ lie in one component of $Y-R_{a_j}$, and $\chi_{a_j}(a_i)=0$. Then $\chi_{a_3}(a_3)=\chi_{a_3}(a_1)+\chi_{a_3}(a_2)=0$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:blockinv}
Let $B$ be a $2$-connected graph and $y\in\Aut(B)$ an involution.

\textup{(a)} If $y$ fixes at least two vertices, some $y$-fixed vertex lies on a cycle of $B-F_y$; so $y$ obstructs in $B$.

\textup{(b)} If $y$ fixes exactly one vertex $v$, then $y$ obstructs in $B$ if and only if two neighbors of $v$ lie in one component of $(B-v)-R_y$. This holds if $\deg_B(v)\ge3$; if $\deg_B(v)=2$ it holds if and only if $(B-v)-R_y$ is connected.
\end{lemma}

\begin{proof}
(a) As $B$ is connected and has both fixed vertices and, since $y\neq1$, moved vertices, some fixed vertex $x$ has a neighbor $w$ with $y(w)\neq w$. The graph $B-x$ is connected and contains a second fixed vertex $x'$, so there is a path $x,w,\dots,x'$ in $B$. Apply Lemma~\ref{lem:path} to the graph $B$ and $H=\langle y\rangle$.

(b) No edge of $B$ has two fixed ends, so $F_y=R_y$, and no edge at $v$ lies in $R_y$. Hence $B-F_y$ consists of $(B-v)-R_y$, the vertex $v$ and all edges at $v$, and $v$ lies on a cycle of it if and only if two neighbors of $v$ are joined in $(B-v)-R_y$. The graph $B-v$ is connected and $y$ acts on it without fixed vertex; by Lemma~\ref{lem:free}(a), $(B-v)-R_y$ is connected or has two components $D$, $y(D)$. Of three neighbors of $v$, two lie in one component. If $v$ has exactly two neighbors $w,w'$, then $w'=y(w)$, and $w\in D$ gives $w'\in y(D)$.
\end{proof}

\begin{lemma}\label{lem:straight}
Let $B$ be a $2$-connected block of $G$, $q\in\Aut(G)$ with $q(B)=B$, and $N\ge1$ with $(q|_B)^N=1$. Then there is $t\in\Aut(G)$ with $t^N=1$ and $t|_B=q|_B$ such that $t(L_b)=L_{q(b)}$ for every $b\in V(B)$, and $t$ is the identity on $L_b$ when $q(b)=b$.
\end{lemma}

\begin{proof}
$q$ maps $L_b$ isomorphically onto $L_{q(b)}$. Let $b_0,b_1=q(b_0),\dots,b_{r-1}$ be an orbit of $q$ on $V(B)$; then $r$ divides $N$. Define $t=q$ on $L_{b_0},\dots,L_{b_{r-2}}$ and $t=(q^{r-1}|_{L_{b_0}})^{-1}$ on $L_{b_{r-1}}$; for $r=1$ this is the identity on $L_{b_0}$. Do this for every orbit, and put $t=q$ on $B$. The definitions agree at the vertices $b_i$, since $(q^{r-1})^{-1}(b_{r-1})=b_0=q(b_{r-1})$. By Lemma~\ref{lem:blocks}(b), $t$ is a bijection of $V$ that maps edges to edges, each edge lying in $B$ or in one lobe. On $L_{b_0}\cup\dots\cup L_{b_{r-1}}$ we have $t^r=1$, and $t^N=(q|_B)^N=1$ on $B$.
\end{proof}

\subsection{The remaining implications of the main theorem}

We prove (2)$\Rightarrow$(4)$\Rightarrow$(3)$\Rightarrow$(2) of Theorem~\ref{thm:main}.

(3)$\Rightarrow$(2) is clear: $\langle t\rangle$ is a $2$-group.

\emph{(4)$\Rightarrow$(3).} ($\alpha$) $g(M)$ is another component of $G-v$. Let $t=g$ on $M$, $t=g^{-1}$ on $g(M)$, and the identity elsewhere. There are no edges between different components of $G-v$, and $g$ fixes $v$, so $t$ is an automorphism; it is an involution fixing $v$. A vertex $x\in M$ is not adjacent to $t(x)\in g(M)$, so no edge with an end in $M$ lies in $F_t$. Two neighbors of $v$ in $M$ and a path in $M$ between them give a cycle through $v$ in $G-F_t$. So $t$ obstructs.

($\beta$) Let $q\in\Aut(G)$ with $q(B)=B$ and $q|_B=y$, and let $t$ be given by Lemma~\ref{lem:straight} with $N=2$. Then $t$ is an involution, and an edge of $B$ is fixed by $t$ if and only if it is fixed by $y$. If a $y$-fixed vertex of $B$ lies on a cycle of $B-F_y$, this is a $t$-fixed vertex on a cycle of $G-F_t$. If $y$ fixes no vertex of $B$ and $B-R_y$ is connected, then $t$ fixes no vertex, as $t(L_b)=L_{y(b)}\neq L_b$. A vertex of $L_b-b$ is not adjacent to a vertex of another lobe, so $R_t=R_y$. Then $G-R_t$ contains $B-R_y$ and all lobes, each connected and containing a vertex of $B$; so it is connected. In both cases $t$ obstructs.

\emph{(2)$\Rightarrow$(4).} Let $Q$ be a $2$-subgroup of $\Aut(G)$ that obstructs. There are two cases, by Definition~\ref{def:obstruct}: A, $V^Q\neq\emptyset$, and B, $V^Q=\emptyset$. In case A, with $B$ the block of a cycle through a free vertex $v$: either some element of $Q$ moves $B$ (A0) or none does, and then $\deg_B(v)\ge3$ (A1), or $\deg_B(v)=2$ (as $v$ lies on a cycle in $B$) and some involution of $\bar Q$ fixes a second vertex of $B$ (A2) or none does (A3). In case B, with $B$ a block that $Q$ maps onto itself: some involution of $\bar Q$ fixes a vertex of $B$ (B1) or none does (B2).

\emph{Case A: $V^Q\neq\emptyset$.} Some $v\in V^Q$ lies on a cycle $C$ of $G-F_Q$. Let $B$ be the block containing $C$; it is $2$-connected. The two edges of $C$ at $v$ are not in $F_Q$, so their other ends, which lie in $B$, are not fixed by $Q$.

\emph{A0: some $q\in Q$ has $q(B)\neq B$.} Then $v$ lies in the two blocks $B$ and $q(B)$, so it is a cut vertex. Let $M$ be the component of $G-v$ containing $B-v$. By Lemma~\ref{lem:blocks}(a), $q(M)\supseteq q(B)-v$ is a different component. $M$ contains the two neighbors of $v$ on $C$. So ($\alpha$) holds with $g=q$.

\emph{Otherwise} $q(B)=B$ for all $q\in Q$, and the group $\bar Q\le A_B$ of restrictions of $Q$ to $B$ is a nontrivial $2$-group fixing $v$.

\emph{A1: $\deg_B(v)\ge3$.} Let $y\in\bar Q$ be an involution; one exists because $\bar Q$ is a nontrivial $2$-group. It fixes $v$, and Lemma~\ref{lem:blockinv}(a) or (b) shows that $y$ obstructs in $B$: ($\beta$).

\emph{A2: $\deg_B(v)=2$ and some involution $y\in\bar Q$ fixes a second vertex of $B$.} Lemma~\ref{lem:blockinv}(a): ($\beta$).

\emph{A3: $\deg_B(v)=2$ and every involution of $\bar Q$ fixes only $v$ in $B$.} The stabilizer in $\bar Q$ of each vertex $x$ of $B-v$ is trivial: it is a $2$-group, and if it were nontrivial it would contain an involution fixing $x$ and $v$, against the case hypothesis. The orbit of a neighbor $w$ of $v$ then has $|\bar Q|$ elements, all of them neighbors of $v$ in $B$, of which there are two; so $|\bar Q|=2$ and $\bar Q=\langle y\rangle$. The edges of $B$ fixed by $y$ are those in $F_Q$, so $C$ is a cycle of $B-F_y$ through the $y$-fixed vertex $v$: ($\beta$).

\emph{Case B: $V^Q=\emptyset$ and $G-F_Q$ is connected.} By Lemma~\ref{lem:blocks}(c), $Q$ maps a block $B$ onto itself. If $B$ were a single edge, its ends would be exchanged by some element of $Q$ and it would lie in $F_Q$; but it is a bridge, and $G-F_Q$ would be disconnected. So $B$ is $2$-connected, and $\bar Q$, the group of restrictions of $Q$ to $B$, is a nontrivial $2$-group without a common fixed vertex in $B$.

\emph{B1: some involution of $\bar Q$ fixes a vertex of $B$.} Let $z$ be an involution in the center of $\bar Q$. If $z$ fixes a vertex of $B$, the set of its fixed vertices in $B$ is $\bar Q$-invariant and contains no vertex fixed by all of $\bar Q$, so it has at least two elements; Lemma~\ref{lem:blockinv}(a) gives ($\beta$) with $y=z$. If $z$ fixes no vertex of $B$ and the involution $y\in\bar Q$ fixes $x$, then $y$ also fixes $z(x)\neq x$; Lemma~\ref{lem:blockinv}(a) gives ($\beta$).

\emph{B2: no involution of $\bar Q$ fixes a vertex of $B$.} Then only the identity of $\bar Q$ fixes a vertex of $B$. An edge outside $B$ lies in a lobe $L_b$, and an element of $Q$ that moves $b$ maps $L_b$ to a different lobe; so $F_Q$ is the set of edges of $B$ fixed by $\bar Q$. If $|\bar Q|=2$, then $\bar Q=\langle y\rangle$ and $F_Q=R_y$; as $G-F_Q$ is connected and a path between two vertices of $B$ lies in $B$ (Lemma~\ref{lem:blocks}(b)), $B-R_y$ is connected. If $|\bar Q|\ge4$, Lemma~\ref{lem:free}(b) for $Y=B$ and $L=\bar Q$ gives an involution $y\in\bar Q$ with $B-R_y$ connected. In both cases $y$ fixes no vertex of $B$ and obstructs in $B$: ($\beta$). \qed

\begin{proof}[Proof of Corollary~\ref{cor:2conn}]
$G$ is its only block and has no cut vertex, so by Theorem~\ref{thm:main} a refutation exists if and only if no involution of $\Aut(G)$ obstructs in $G$. By Lemma~\ref{lem:blockinv}, an involution with a fixed vertex obstructs, all degrees being at least $3$. So a refutation exists if and only if every involution $t$ fixes no vertex and has $G-R_t$ disconnected. Assume this. Then in a Sylow $2$-subgroup $P$ of $\Aut(G)$ only the identity fixes a vertex, and $|P|\ge4$ is excluded by Lemma~\ref{lem:free}(b); so $|\Aut(G)|$ is odd or $\equiv2\pmod4$. Conversely, if $|\Aut(G)|$ is odd there is no involution. If $n$ is odd, every involution fixes a vertex.
\end{proof}

\begin{proof}[Proof of Example~\ref{ex:small}(b)]
$C_n$ is its only block, and $A_B$ is the dihedral group of order $2n$. For even $n$ the reflection through two opposite vertices fixes two vertices and obstructs by Lemma~\ref{lem:blockinv}(a). For odd $n$ every involution is a reflection $y$ fixing exactly one vertex $v$, of degree $2$; the path $C_n-v$ has an even number of vertices, $y$ reverses it, $R_y$ is its middle edge, and $(C_n-v)-R_y$ is disconnected. By Lemma~\ref{lem:blockinv}(b) no involution obstructs.
\end{proof}

\section{The decision procedure}\label{sec:decide}

\paragraph{Procedure.} Input: $G$ and generators of $A=\Aut(G)$.
\begin{enumerate}[1.]
\item Compute the blocks and cut vertices of $G$, and the action of the generators on the set of blocks.
\item For each cut vertex $v$ compute generators of the stabilizer $A_v$. If a generator of $A_v$ maps a component $M$ of $G-v$ that contains at least two neighbors of $v$ to another component, answer YES.
\item For one block $B$ in each $A$-orbit of $2$-connected blocks, compute generators of $A_B$ (the stabilizer of the point $B$, restricted to $V(B)$).
\begin{enumerate}[(a)]
\item If $B$ is a cycle, list $A_B$ (at most $2|V(B)|$ elements) and test whether one of its involutions obstructs in $B$.
\item Otherwise, for each $v\in V(B)$ with $\deg_B(v)\ge3$ compute the order of the stabilizer of $v$ in $A_B$; if one is even, answer YES. If all are odd, fix one such vertex $z$. For each $z'\neq z$ in the $A_B$-orbit of $z$, look for $g\in A_B$ exchanging $z$ and $z'$: take $g_0\in A_B$ with $g_0(z)=z'$ and look for $h$ in the stabilizer of $z$ with $h(z')=g_0^{-1}(z)$; if $h$ exists put $g=g_0h$, which exchanges $z$ and $z'$, and $y=g^k$ with $k$ the order of $g^2$, and test whether $y$ obstructs in $B$.
\end{enumerate}
If a test succeeds, answer YES.
\item Answer NO.
\end{enumerate}

The proof that the procedure is correct and runs in polynomial time, with the count of stabilizer computations, is in Appendix~\ref{app:decide}; it rests on Lemmas~\ref{lem:hub} and~\ref{lem:rep} there.

\section*{Status}

Version~1, December 2026, of a record on the preprint server Hexagon (hexagonmath.org). No formal (Lean) or other machine-checked proof accompanies this note. Corrections are posted as new versions of this record.

\section*{AI use statement}

This note follows the Simons Institute working-group template for AI-use statements.

\begin{center}
\begin{tabular}{ll}
Asking the research question & Yes\\
Coming up with the approach & Yes\\
Proof development & Yes\\
Writing and exposition & Yes\\
Checking for bugs & Yes\\
Other supporting tasks (literature search, computation) & Yes
\end{tabular}
\end{center}

AI systems are not authors. The author directed the project and is responsible for this note. Anthropic's Claude models, through Claude Code, produced the results, proofs and text: Claude Opus 5.5 found and proved the criterion for cubic graphs; Claude Fable 5.2 found and proved the general criterion, the version for odd primes and the decision procedure, and wrote this note; separate Claude Opus 5.5 and Claude Sonnet 5.5 instances re-derived the statements and proofs. These checks are not peer review.

\appendix

\section{Odd primes}\label{app:oddp}

Let $p$ be an odd prime, $\kk$ a field of characteristic $p$, $G$ as before, and $c\in\F_p^V$ with $\sum_vc_v\neq0$. An \emph{arc} is an ordered pair $(x,x')$ with $\{x,x'\}\in E$, and a \emph{flow} is a function $a$ from the arcs to $\F_p$ with $a(x',x)=-a(x,x')$; put $\partial a(v)=\sum_{w\in N(v)}a(v,w)$, where $N(v)$ is the set of neighbors of $v$. The system $\mathcal L_p(G,c)$ has $p$ variables for every edge, written $x_{(x,x'),i}$ ($i\in\F_p$) with $x_{(x',x),i}=x_{(x,x'),-i}$, and the axioms
\begin{align*}
O_e&=\sum_{i\in\F_p}x_{(x,x'),i}-1&&(e=\{x,x'\}\in E),\\
V_{v,s}&=\sum_{w\in N(v)}\sum_{j\in\F_p}(j+s_w)\,x_{(v,w),j}-c_v-\sum_{w\in N(v)}s_w&&(v\in V,\ s\in\F_p^{N(v)}),
\end{align*}
together with the Boolean axioms. A $0/1$ point at which every $O_e$ vanishes has exactly one variable equal to $1$ on every edge (the number of ones is at most $p$ and is $1$ modulo $p$); it is given by a flow $a$ with $x_{(x,x'),i}=1$ exactly when $i=a(x,x')$, and there $V_{v,s}$ takes the value $\partial a(v)-c_v$. As $\sum_v\partial a(v)=0\neq\sum_vc_v$, the system has no $0/1$ solution. The group is
\[
\Gh_p=\{(\pi,\delta):\ \pi\in\Aut(G),\ \delta\text{ a flow},\ \partial\delta=c\circ\pi-c\},\qquad(\pi,\delta):\ x_{(x,x'),i}\mapsto x_{(\pi(x),\pi(x')),\,i+\delta(x,x')} .
\]
It maps $V_{v,s}$ to $V_{\pi(v),s'}$ with $s'_{\pi(w)}=s_w-\delta(v,w)$, and $\rho:\Gh_p\to\Aut(G)$ is onto. For $H\le\Aut(G)$ let $E_H$ be the set of edges with both ends in $V^H$. We say $H$ \emph{$p$-obstructs} if $V^H=\emptyset$, or some vertex of $V^H$ lies on a cycle of $G-E_H$; an automorphism $t$ $p$-obstructs if $\langle t\rangle$ does.

\begin{theorem}\label{thm:oddp}
Let $p$ be an odd prime, $G$ a connected simple graph with $n\ge2$ vertices, $c\in\F_p^V$ with $\sum_vc_v\neq0$, and $\kk$ a field of characteristic $p$. The following are equivalent.
\begin{enumerate}[(1)]
\item $\mathcal L_p(G,c)$ has no $\Gh_p$-symmetric linear refutation over $\kk$.
\item Some $p$-subgroup of $\Aut(G)$ $p$-obstructs.
\item Some element of order $p$ of $\Aut(G)$ $p$-obstructs.
\item \textup{($\alpha_p$)} There are a cut vertex $v$ and a component $M$ of $G-v$ that contains at least two neighbors of $v$ and whose orbit, under the action of the stabilizer of $v$ in $\Aut(G)$ on the components of $G-v$, has at least $p$ elements; or \textup{($\beta_p$)} $p$ divides $|A_B|$ for some $2$-connected block $B$.
\end{enumerate}
\end{theorem}

For example, on the cycle $C_n$ ($n\ge3$) a symmetric linear refutation of $\mathcal L_p$ exists if and only if $p$ does not divide $n$ (here $|A_B|=2n$), and on a tree it always exists.

\begin{proposition}\label{prop:smithp}
Let $Q\le\Aut(G)$ be a $p$-group. There is a $p$-subgroup $K\le\Gh_p$ with $\rho(K)=Q$ and $\Sys(K)\neq\emptyset$ if and only if $Q$ $p$-obstructs.
\end{proposition}

\begin{proof}
The proof follows that of Proposition~\ref{prop:smith}; we give each step. An automorphism of odd order that maps an edge to itself fixes both its ends. So $F_Q=E_Q$; and if $(\sigma,\delta)\in\Gh_p$ with $\sigma\in Q$ fixes $V_{v,s}$, then $\sigma$ maps $E(v)$ to itself and $\sigma(v)=v$.

\emph{Change of charge.} If $c'$ has the same sum as $c$, there is a flow $\delta_0$ with $\partial\delta_0=c'-c$, and the shift $x_{(x,x'),i}\mapsto x_{(x,x'),i+\delta_0(x,x')}$ maps the axioms of $\mathcal L_p(G,c)$ onto those of $\mathcal L_p(G,c')$ and conjugates $\Gh_p(G,c)$ onto $\Gh_p(G,c')$ without changing $\rho$. So we may take $c=\gamma1_u$ with $\gamma=\sum_vc_v\neq0$, and $u\in V^Q$ if $V^Q\neq\emptyset$.

\emph{Reduction to one group.} Let $\Kmax=\{(\sigma,\delta)\in\Gh_p:\sigma\in Q,\ \delta=0\text{ on }E_Q\}$, a $p$-group. Let $K$ be a $p$-subgroup with $\rho(K)=Q$ and $b\in\Sys(K)$. For $e\in E_Q$ the axiom $O_e$ is $K$-invariant, so the sum of the $p$ values of $b$ on $e$ is $1$. An element of $K$ with $\delta\neq0$ on $e$ permutes the $p$ variables of $e$ cyclically, which would make these values equal and their sum $0$. So $K\le\Kmax$ and $\rho(\Kmax)=Q$. Let $b'$ agree with $b$ on the variables of $E_Q$ and be $0$ elsewhere; it is $\Kmax$-fixed. A $\Kmax$-invariant $O_e$ has $e\in E_Q$, where $b'$ agrees with $b$. Let $V_{v,s}$ be $\Kmax$-invariant, hence $K$-invariant, and $\mathcal O$ a $Q$-orbit of neighbors of $v$ outside $V^Q$. $K$ permutes the pairs $(w,j)$ with $w\in\mathcal O$, $j\in\F_p$, by $(w,j)\mapsto(\sigma(w),j+\delta(v,w))$; this preserves the coefficient $j+s_w$ (invariance of $V_{v,s}$ says $s_{\sigma(w)}=s_w-\delta(v,w)$) and the value of $b$. Each $K$-orbit of pairs maps onto $\mathcal O$, so its size is divisible by $|\mathcal O|$, a power of $p$ greater than $1$, and it contributes $0$ to $V_{v,s}(b)$. Hence $V_{v,s}(b')=V_{v,s}(b)=0$ and $b'\in\Sys(\Kmax)$. So the left side of the proposition is equivalent to: $\rho(\Kmax)=Q$ and $\Sys(\Kmax)\neq\emptyset$.

\emph{Case $V^Q=\emptyset$.} Then $E_Q=\emptyset$, $\Kmax=\rho^{-1}(Q)$ maps onto $Q$, no axiom $O_e$ or $V_{v,s}$ is $\Kmax$-invariant, and the all-zero point lies in $\Sys(\Kmax)$.

\emph{Case $V^Q\neq\emptyset$, $c=\gamma1_u$, $u\in V^Q$.} Now $\Kmax$ consists of the $(\sigma,\delta)$ with $\sigma\in Q$ and $\delta$ a flow with $\partial\delta=0$ vanishing on $E_Q$. An edge carries a nonzero value of such a flow if and only if it lies on a cycle of $G-E_Q$. Call $v\in V^Q$ free if it lies on such a cycle. At a free vertex no $V_{v,s}$ is invariant. At a vertex $v\in V^Q$ that is not free, $V_{v,s}$ is invariant if and only if $s$ is constant on the $Q$-orbits of $N(v)$. Let $b$ be $\Kmax$-fixed with $O_e(b)=0$ for $e\in E_Q$, given on $E_Q$ by values $a(v,w)$. For an invariant $V_{v,s}$ at a vertex that is not free, the terms of the neighbors outside $V^Q$ cancel over each $Q$-orbit (its size is divisible by $p$, and $b$ is fixed by the elements $(\sigma,0)$), as do the constants $s_w$; so $V_{v,s}(b)=\sum_{w\in N(v)\cap V^Q}a(v,w)-\gamma[v=u]$. Conversely, for a flow $a$ on the edges of $E_Q$ the point that is $[i=a(x,x')]$ on these edges and $0$ elsewhere is $\Kmax$-fixed, and the elements $(\sigma,0)\in\Kmax$ give $\rho(\Kmax)=Q$. Thus $\Sys(\Kmax)\neq\emptyset$ if and only if the flow equations $\sum_{w\in N(v)\cap V^Q}a(v,w)=\gamma[v=u]$ at the vertices of $V^Q$ that are not free are solvable, that is, if and only if the component of $u$ in the graph on $V^Q$ with edge set $E_Q$ contains a free vertex. As in Proposition~\ref{prop:smith}, this holds for a suitable $u\in V^Q$ if and only if some vertex of $V^Q$ is free.
\end{proof}

\begin{lemma}\label{lem:pathp}
Let $H\le\Aut(G)$ and let $x_0,\dots,x_m$ be a path with $x_0\neq x_m$ in $V^H$ and $x_1\notin V^H$. Then $x_0$ lies on a cycle of $G-E_H$.
\end{lemma}

\begin{proof}
Let $W$ be the flow with value $1$ on the arcs $(x_{i},x_{i+1})$ of the path and $0$ on the edges off the path, and $a\in H$ with $a(x_1)\neq x_1$. The flow $W-a(W)$ has boundary $0$. On an edge with both ends fixed by $H$ the flows $W$ and $a(W)$ agree. On the arc $(x_0,x_1)$, $W$ has value $1$ and $a(W)$ has the value of $W$ on $(x_0,a^{-1}(x_1))$, which is $0$. An edge with a nonzero value in a flow of boundary $0$ lies on a cycle of the support of the flow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:oddp}]
(1)$\Leftrightarrow$(2) follows from Lemma~\ref{lem:fix} and Proposition~\ref{prop:smithp}, the axioms having degree $1$; (3)$\Rightarrow$(2) is clear.

\emph{A claim.} Let $B$ be a $2$-connected block and $t\in\Aut(G)$ of order $p$ with $t(B)=B$, $t|_B\neq1$, $t(L_b)=L_{t(b)}$ for $b\in V(B)$, and $t$ the identity on $L_b$ when $t(b)=b$. Then $t$ $p$-obstructs. If $t$ fixes no vertex of $B$, it fixes no vertex of $G$. If $t$ fixes exactly one vertex $v$ of $B$, no edge of $B$ has two fixed ends, and $v$ lies on a cycle of $B$. If $t$ fixes at least two vertices of $B$, some fixed vertex $x$ of $B$ has a neighbor $w$ in $B$ that is moved, $B-x$ contains a path from $w$ to a second fixed vertex, and Lemma~\ref{lem:pathp} applies.

\emph{(4)$\Rightarrow$(3).} ($\beta_p$) By Cauchy's theorem $A_B$ has an element of order $p$; it is the restriction of some $q\in\Aut(G)$ with $q(B)=B$. Lemma~\ref{lem:straight} with $N=p$ gives $t$ of order $p$ as in the claim. ($\alpha_p$) Let $M_0=M,M_1,\dots,M_{p-1}$ be different components in the orbit and $g_i\in\Aut(G)$ with $g_i(v)=v$, $g_i(M_0)=M_i$, $g_0=1$. Let $t=g_{i+1}g_i^{-1}$ on $M_i$ for $i<p-1$, $t=g_{p-1}^{-1}$ on $M_{p-1}$, and the identity elsewhere. Then $t$ is an automorphism of order $p$ that fixes $v$ and moves every vertex of $M_0$, and a cycle through $v$ in $M_0\cup\{v\}$ avoids $E_{\langle t\rangle}$.

\emph{(2)$\Rightarrow$(4).} Let the $p$-group $Q$ $p$-obstruct. If $V^Q=\emptyset$, then $Q$ maps a block $B$ onto itself (Lemma~\ref{lem:blocks}(c)); $B$ is not a single edge, whose ends a group of odd order would fix; so $B$ is $2$-connected and the restriction of $Q$ to $B$ is a nontrivial $p$-subgroup of $A_B$: ($\beta_p$). If $V^Q\neq\emptyset$, let $v\in V^Q$ lie on a cycle $C$ of $G-E_Q$ and $B$ be the block of $C$. If $q(B)\neq B$ for some $q\in Q$, then $v$ is a cut vertex, the component $M$ of $G-v$ containing $B-v$ contains two neighbors of $v$ and has $q(M)\neq M$ (Lemma~\ref{lem:blocks}(a)), and its orbit under $\langle q\rangle$ has size a power of $p$ greater than $1$: ($\alpha_p$). Otherwise $Q$ maps $B$ onto itself and acts nontrivially on $B$, the two neighbors of $v$ on $C$ being moved: ($\beta_p$).
\end{proof}

\section{Proof of part (b) of the fixed-point lemma}\label{app:fixb}

This appendix proves Lemma~\ref{lem:fix}(b). Let $P$ be a Sylow $p$-subgroup of $\Gamma$. \emph{Step 1: functions.} Choose one point $b$ in each $P$-orbit on $\{0,1\}^X$ and let $P_b$ be its stabilizer in $P$. As $b$ is $P_b$-fixed and $\Sys(P_b)=\emptyset$, there is $f_b\in\mathcal F_0$ with $\kappa\cdot f_b=f_b$ for all $\kappa\in P_b$ and $f_b(b)\neq0$. For $f\in\mathcal F_0$ and $b'\in\{0,1\}^X$ define $\hat g_f(b')=1/f_b(b)$ if $b'=\pi b$ and $f=\pi\cdot f_b$ for the chosen point $b$ of the orbit of $b'$ and some $\pi\in P$, and $\hat g_f(b')=0$ otherwise. Then $\hat g_{\pi\cdot f}(\pi b')=\hat g_f(b')$ for $\pi\in P$. At $b'=\pi b$ the nonzero values $\hat g_f(b')$ occur for $f=\pi'\cdot f_b$ with $\pi'b=\pi b$; then $\pi^{-1}\pi'\in P_b$ fixes $f_b$, so $f=\pi\cdot f_b$ is the only such axiom, and
\[
\sum_{f\in\mathcal F_0}\hat g_f(b')f(b')=\frac{(\pi\cdot f_b)(\pi b)}{f_b(b)}=1\qquad\text{for every }b'\in\{0,1\}^X.
\]
\emph{Step 2: polynomials.} Let $g_f$ be the multilinear polynomial that agrees with $\hat g_f$ on $\{0,1\}^X$. It is unique, and $\pi\cdot g_f$ is multilinear and agrees with $\hat g_{\pi\cdot f}$ on $\{0,1\}^X$, so $g_{\pi\cdot f}=\pi\cdot g_f$ for $\pi\in P$. The polynomial $D=\sum_{f\in\mathcal F_0}g_ff-1$ is $P$-invariant and vanishes on $\{0,1\}^X$. Since each $g_f$ is multilinear and each $f$ has degree at most $1$, every monomial of $D$ is a product $x_S=\prod_{x\in S}x$ for a set $S\subseteq X$, or $x_v\,x_S$ with $v\in S$. Write $\lambda_{S,v}$ for the coefficient of $x_v\,x_S$ in $D$ and put $h_v=\sum_{S\ni v}\lambda_{S,v}\,x_{S\setminus\{v\}}$. As $x_vx_S=(x_v^2-x_v)x_{S\setminus\{v\}}+x_S$, the polynomial $D-\sum_{v\in X}h_v\,(x_v^2-x_v)$ is multilinear and vanishes on $\{0,1\}^X$, so it is $0$. The coefficients satisfy $\lambda_{\pi(S),\pi(v)}=\lambda_{S,v}$ because $D$ is $P$-invariant; hence $\pi\cdot h_v=h_{\pi(v)}$. So
\[
C_P=\sum_{f\in\mathcal F_0}y_f\,g_f-\sum_{v\in X}y_{x_v^2-x_v}\,h_v
\]
is a $P$-symmetric linear refutation. \emph{Step 3: averaging.} The index $N=[\Gamma:P]$ is prime to $p$. Put $C=N^{-1}\sum_{\gamma P}\gamma\cdot C_P$, the sum over the left cosets of $P$; the summand depends only on the coset because $C_P$ is $P$-invariant. $C$ is linear in the $y_f$ and $\Gamma$-invariant. Substituting $f$ for $y_f$ commutes with the action of $\Gamma$, since $\gamma(y_f)=y_{\gamma\cdot f}$; so each $\gamma\cdot C_P$ becomes $\gamma\cdot1=1$ and $C$ becomes $N^{-1}N=1$.

\section{Proof of the lemma on blocks}\label{app:blocks}

This appendix proves Lemma~\ref{lem:blocks}. A connected subgraph without a cut vertex that contains a block equals it. If $B_1$ is a connected subgraph without a cut vertex and $W$ is a path between two different vertices of $B_1$ with no inner vertex in $B_1$, then $B_1\cup W$ is connected without a cut vertex: deleting a vertex leaves $B_1$ or $B_1$ minus a vertex, which is connected, with the rest of $W$ attached to it.

(a) $B\cap B'=\{v\}$. Suppose a path of $G-v$ joins $B-v$ to $B'-v$; shorten it to a path $W$ from $x\in B-v$ to $x'\in B'-v$ with no inner vertex in $B\cup B'$. The graph $B\cup B'\cup W$ is connected, and it stays connected when one vertex $w$ is deleted: $B-w$ and $B'-w$ are connected; if $w\neq v$ they share $v$, and what is left of $W$ consists of at most two paths, each attached to $x$ or to $x'$, whichever is not $w$; if $w=v$ they are joined by $W$. So $B\cup B'\cup W$ is a connected subgraph without a cut vertex that properly contains $B$, contradicting the maximality of $B$.

(b) Let $x\notin V(B)$. Two paths from $x$ to $B$ with no inner vertex in $B$ always end at the same vertex: otherwise their union contains a path between two different vertices of $B$ with no inner vertex in $B$, contradicting maximality. Call this vertex $\beta(x)$, and put $\beta(b)=b$ for $b\in V(B)$. A path from $x$ to a vertex of $B-\beta(x)$ passes $\beta(x)$, so $x\in L_{\beta(x)}$; and for $b\neq\beta(x)$ a path from $x$ to $\beta(x)$ with no inner vertex in $B$ avoids $b$, so $x$ lies in the component of $G-b$ containing $B-b$ and $x\notin L_b$. Hence $V(L_b)=\beta^{-1}(b)$. Each $L_b$ is connected and $L_b\cap B=\{b\}$. For an edge $\{x,x'\}$ not in $B$ with $x\notin V(B)$, a path from $x'$ through $x$ shows $\beta(x')=\beta(x)$ when $x'\notin V(B)$, and $x'=\beta(x)$ when $x'\in V(B)$; an edge with both ends in $V(B)$ lies in $B$ by maximality. A path between two vertices of $B$ that leaves $B$ at $b$ enters $L_b-b$ and can return to $B$ only through $b$; so it does not leave $B$.

(c) Remove all leaves of the tree of blocks and cut vertices simultaneously, and repeat while more than two nodes remain. The process commutes with the action of $H$ and ends with one node, or with two adjacent nodes, a block and a cut vertex, each of which is then fixed by $H$.

\section{Proof of the theorem on the decision procedure}\label{app:decide}

This appendix proves Theorem~\ref{thm:decide}. We first prove two lemmas.

\begin{lemma}\label{lem:hub}
Let $B$ be a $2$-connected block of $G$ and $v\in V(B)$ with $\deg_B(v)\ge3$. If the stabilizer of $v$ in $A_B$ has even order, then \textup{($\beta$)} of Theorem~\ref{thm:main} holds.
\end{lemma}

\begin{proof}
The stabilizer contains an involution $y$ by Cauchy's theorem; $y$ fixes $v$ and obstructs in $B$ by Lemma~\ref{lem:blockinv}.
\end{proof}

\begin{lemma}\label{lem:rep}
Let a group $A$ act on a set, and let $z\neq z'$ be points such that the stabilizer $A_z$ is finite of odd order. \textup{(i)} If $g\in A$ exchanges $z$ and $z'$ and $k$ is the order of $g^2$, then $k$ is odd and $g^k$ is an involution exchanging $z$ and $z'$. \textup{(ii)} If $y$ and $y'$ are involutions of $A$ exchanging $z$ and $z'$, then $y'=a^{-1}ya$ for some $a\in A_z$.
\end{lemma}

\begin{proof}
(i) $g^2$ lies in the finite group $A_z$ of odd order, so $k$ is odd; $(g^k)^2=1$, and $g^k$ exchanges $z$ and $z'$ because $k$ is odd. (ii) The product $r=yy'$ lies in the finite group $A_z$, so it has odd order $m$. As $yry=r^{-1}$, we get $r^{-j}yr^{j}=yr^{2j}$, which equals $yr=y'$ for $j=(m+1)/2$.
\end{proof}

By Theorem~\ref{thm:main} it suffices to decide (4). \emph{Correctness.} A YES in step 2 is ($\alpha$); a YES in step 3 is ($\beta$), by Lemma~\ref{lem:hub} in the first half of 3(b). Conversely, ($\alpha$) holds for $v$ and $M$ if and only if the orbit of $M$ under $A_v$ has more than one element, if and only if a generator of $A_v$ moves $M$. Condition ($\beta$) for $B$ and $y$ is preserved when $B$ is replaced by its image under an element of $A$ and when $y$ is conjugated in $A_B$. Step 3(a) tests every involution of $A_B$. In step 3(b) a $2$-connected graph that is not a cycle has a vertex of degree at least $3$; if all stabilizers of such vertices have odd order, every involution of $A_B$ moves $z$ and so exchanges $z$ with some $z'$. An element $g\in A_B$ exchanging $z$ and $z'$ exists if and only if the required $h$ exists (take $h=g_0^{-1}g$), and then $g=g_0h$ exchanges them. By Lemma~\ref{lem:rep}, $y=g^k$ is an involution exchanging $z$ and $z'$, and every involution of $A_B$ exchanging them is conjugate to $y$ in $A_B$.

\emph{Running time.} Blocks and cut vertices are found in time $O(n+|E|)$. The group $A$ acts on the union of $V$ and the set of blocks, at most $2n-1$ points. Given generators of a permutation group, its order and generators of a point stabilizer are computed in polynomial time \cite[Lemma~1.2(i) and (iii)]{Luk82}, and orbits are found by transitive closure \cite[p.~46]{Luk82}, and recording, for each point reached, the generator that reached it gives a product of generators mapping the base point to it. A test whether an involution of $B$ obstructs in $B$ takes time $O(|V(B)|+|E(B)|)$ (find the fixed vertices and edges, then the bridges of $B-F_y$, or the components of $B-R_y$). Step 3(a) tests at most $|V(B)|+1$ involutions, step 3(b) at most $|V(B)|-1$. Point stabilizers are computed once per cut vertex, once per chosen block, and once per vertex of degree at least $3$ of a chosen block that is not a cycle. The sum of $|V(B)|-1$ over all blocks is $n-1$ (count the edges of the tree of blocks and cut vertices), a block that is not a cycle and not an edge has at least $4$ vertices, and there are at most $n-2$ cut vertices; so the number of stabilizer computations is at most $(n-2)+\tfrac53(n-1)<3n$. The order $k$ of $g^2$ is the least common multiple of its cycle lengths, and $g^k$ is computed cycle by cycle.

\end{document}